\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.08in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\newcommand{\F}{\mathbb F_2}
\newcommand{\Pp}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\one}{\mathbf 1}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\sech}{\operatorname{sech}}
\newcommand{\atanh}{\operatorname{arctanh}}
\newcommand{\ML}{\mathrm{ML}}

\newcommand{\MPH}{\mathrm{MPH}}

\newcommand{\vMLBound}{0.237}
\newcommand{\rhoClassBound}{0.330}
\newcommand{\rErrorBound}{0.323}
\newcommand{\gLowBound}{0.988}

\title{A threshold separation between maximum-likelihood and minimum-weight decoding with uniform tie-breaking}
\author{Yan Ru Pei\\\texttt{yanrpei@gmail.com}}
\date{}
\hypersetup{pdftitle={A threshold separation between maximum-likelihood and minimum-weight decoding with uniform tie-breaking},pdfauthor={Yan Ru Pei}}
\begin{document}
\maketitle
\begin{abstract}
For a family of toric CSS codes with two logical qubits and bounded check weights, we prove a threshold separation between maximum-likelihood decoding and specified uniform tie rules, both with a perfect syndrome and with repeated rounds of selectively noisy measurements. Under independent bit flips and a single perfect syndrome, maximum-likelihood decoding succeeds with probability tending to one at each fixed bit-flip rate up to $3/2500$. Minimum-weight decoding fails with probability tending to $3/4$ when sampling uniformly among tied logical classes on $[13/25000,3/2500]$, and when sampling uniformly among minimum-weight errors on $[11/10000,3/2500]$. Every minimum-weight rule succeeds at rates up to $1/5000$. With $L$ rounds on a torus of side length $L$, independent measurement flips of rate $0<q\le 1/2000$ on the extended square checks before the final round, and exact inner checks and final readout, maximum-likelihood decoding still succeeds at bit-flip rates up to $3/2500$. Choosing uniformly among the final classes of maximum-probability histories gives failure probability tending to $3/4$ for rates in $[13/25000,1/2)$, and every maximum-probability-history rule succeeds up to $1/9000$. Exact inner readouts reduce each replacement graph to one parity per round, with distinct effective posterior weights and minimum history costs on a space-time dual graph. Winding cycles bound posterior failure, and zero-cost changes in a single round tie all four final classes. For the perfect syndrome, a signed bond expansion also controls the ratios of minimum-weight counts.
\end{abstract}
\section{Introduction}
\label{sec:intro}

For a toric quantum code, several bit-flip errors can have the same
syndrome and act differently on the encoded state. Errors that differ by
a product of star stabilizers form a logical class within that
syndrome. Maximum-likelihood decoding chooses a class of largest
posterior probability. Minimum-weight decoding chooses an error of
smallest Hamming weight with the observed syndrome. The two choices can
differ because posterior probability adds the weights of all errors in a
class. We show that this distinction can persist as a separation of
thresholds for a family of decorated toric codes, even with repeated
rounds of selectively noisy syndrome measurements.

We consider independent bit flips of rate $p\in(0,1/2)$ and a perfect
syndrome. Failure means that the correction lies outside the logical
class of the actual error. We distinguish two randomized
minimum-weight rules. The \emph{class-uniform} rule chooses uniformly
among the classes that contain a minimum-weight error and then returns
any minimum-weight error in the chosen class. The \emph{error-uniform}
rule chooses uniformly among all minimum-weight errors with the given
syndrome. Its probability of selecting a class is proportional to the
number of such errors in that class. We denote the corresponding
decoder families by $\mathcal D_{\mathrm{cl}}$ and
$\mathcal D_{\mathrm{er}}$. For a family $\mathcal D$, set
\[
  p_{\mathrm{th}}(\mathcal D)
  =\sup\left\{p_*\in[0,1/2):
    \lim_{L\to\infty}\Pp_p(\mathcal D\text{ fails})=0
    \text{ for every }0<p\le p_*\right\}.
\]
All limits below keep $p$ fixed and send the side length $L$ of the
underlying square torus to infinity.

\begin{theorem}[Threshold separation for class-uniform decoding]
\label{thm:main}
The decorated toric code family of Section~\ref{sec:model} has two
logical qubits and check weights bounded independently of $L$.
For every fixed $0<p\le 3/2500$, maximum-likelihood failure tends
to zero. For every fixed $p\in[13/25000,3/2500]$,
$\Pp_p(\mathcal D_{\mathrm{cl}}\text{ fails})\to 3/4$.
Every minimum-weight decoder succeeds with probability tending to one
at every fixed $0<p\le 1/5000$. In particular,
\[
  \frac1{5000}
  \le p_{\mathrm{th}}(\mathcal D_{\mathrm{cl}})
  \le \frac{13}{25000}
  < \frac3{2500}
  \le p_{\mathrm{th}}(\ML).
\]
\end{theorem}

For a given syndrome, index the four logical classes by $c$, with
$c=0$ the class of the actual error. Let $N_c$ be the number of
globally minimum-weight errors in class $c$. Define
\[
  R_L=\max_{c,c'}\left|\frac{N_c}{N_{c'}}-1\right|
  \quad\text{if all counts are positive},\qquad
  R_L=+\infty\quad\text{otherwise}.
\]

\begin{theorem}[Asymptotic equality of counts and uniform-sampling failure]
\label{thm:counts}
For every fixed $p\in[11/10000,1/2)$, $R_L\to 0$ in probability and
\[
  \Pp_p(\mathcal D_{\mathrm{er}}\text{ fails})
  \longrightarrow \frac34 .
\]
Consequently
$1/5000\le p_{\mathrm{th}}(\mathcal D_{\mathrm{er}})
\le 11/10000 < p_{\mathrm{th}}(\ML)$.
Both uniform minimum-weight rules have failure limit $3/4$ throughout
$[11/10000,3/2500]$, where maximum-likelihood failure tends to zero.
\end{theorem}

For repeated measurements, each round adds a fresh independent
bit-flip error of rate $p$, then measures the syndrome of the
accumulated error. The construction replaces every edge of an
$L\times L$ square torus by a fixed graph. Its face checks are of
two kinds. The inner checks lie within replacement graphs, and the
extended square checks follow the boundaries of the original
squares. Each inner readout and the whole final readout are exact.
Each extended square readout before the final round is independently
flipped with probability $q$. All data and measurement flips are
independent. Decoding aims to identify the final logical class given
the full record. Maximum-likelihood decoding uses the posterior
mass of each final class, summing over all histories that end there.
A maximum-probability-history rule chooses a final class containing
a most probable individual history consistent with the readouts.
The class-uniform form, $\MPH_{\rm cl}$, samples uniformly among
those final classes.

\begin{theorem}[Threshold separation for repeated syndrome measurements]
\label{thm:repeated}
In the repeated-measurement model above, let $T=T(L)\ge 1$ and
suppose $L^2 T (0.993)^L\to 0$, as for $T=L$. All rates below are fixed
as $L\to\infty$.
\begin{enumerate}
\item Maximum-likelihood failure tends to zero for
  $0<p\le 3/2500$ and $0<q\le 1/2000$.
\item Class-uniform maximum-probability-history failure tends to
  $3/4$ for $13/25000\le p<1/2$, every $q\in(0,1/2)$, and every
  $T(L)\ge 1$. This assertion holds for arbitrary growth of $T(L)$.
\item Every maximum-probability-history rule has failure tending
  to zero for $0<p\le 1/9000$ and $0<q\le 1/2000$.
\end{enumerate}
\end{theorem}

At fixed $q\in(0,1/2000]$ and for $T(L)$ satisfying the growth
condition, define thresholds by the initial interval of successful
$p$ values as above. Theorem~\ref{thm:repeated} gives
\[
  \frac1{9000}
  \le p_{\mathrm{th}}(\MPH_{\rm cl})
  \le \frac{13}{25000}
  < \frac3{2500}
  \le p_{\mathrm{th}}(\ML).
\]

The tie rule is part of both comparisons. All four classes contain
minimizers with probability tending to one in the separation
intervals. A rule that favors a maximum-likelihood class whenever
it is among the minimizing classes therefore succeeds with probability
tending to one there. In the repeated model this refers to the
minimum cost of a history, including the measurement errors.

The relation between toric decoding and disordered Ising partition
functions and the space-time description of repeated syndromes are
from Dennis et al.\ \cite{DKLP}. The two uniform minimum-weight rules above
also appear in the formulation of most-probable-error decoding by
Wichette et al.\ \cite[Eqs.~(10)--(11) and Proposition~1(3)]{Wichette}.
Zhao and Yan \cite{ZhaoYan} prove a strict gap between
maximum-probability and maximum-likelihood decoding for fixed codes
as an interior Pauli noise rate tends to zero, even with
posterior-optimal tie resolution. Our limit
holds the bit-flip rate fixed while $L$ grows. The two-terminal
replacement graph used below and its local zero-energy ties with a
$2:1$ multiplicity ratio are from \cite[Proposition~9.3]{PeiGadget}.
The finite-torus comparison with a perfect syndrome appeared in the
first version of this work \cite{PeiDecodingV1}. We extend that
comparison to final classes after repeated syndrome measurements.

For the perfect syndrome, Sections~\ref{sec:model} and~\ref{sec:reduction}
reduce the four logical sectors to four twists of the same Ising
model on the square torus. At the channel temperature a winding-cycle
estimate controls the posterior mass of the wrong sectors. At zero
temperature some replacement graphs give the same minimum energy for
both terminal alignments. If the backbone edges with nonzero energy
difference contain no winding cycle, all four twists can be realized
at zero cost. The separate estimate for uniform sampling over
minimizers uses a signed Edwards--Sokal expansion to account for
unequal local multiplicities on zero-cost edges.

For repeated readout, Section~\ref{sec:repeated} uses the same
replacement-graph calculation in each round. Exact inner checks
force a difference between consistent histories to have even parity
at every inner dual vertex. Each replacement graph then carries a
single parity between its adjacent squares. The square checks join
these parities to the differences in measurement errors, giving
closed edge sets in a space-time graph. A cycle whose spatial
projection winds must take at least $L$ spatial steps, which lets
one bound posterior failure and prove low-noise success for every
history tie rule by the same walk count. The zero-cost changes in
one round already produce all four final classes, so the
class-uniform failure result holds for any number of rounds.

\section{The decorated toric code}
\label{sec:model}

Let $T_L$ be the square cellulation with vertex set
$(\mathbb Z/L\mathbb Z)^2$, $L\ge 3$, and $2L^2$ edges. We replace
each edge by the same two-terminal graph $H$ of Pei \cite{PeiGadget},
taking a separate copy for each edge. A dot denotes series composition,
which identifies adjacent terminals. A parallel composition identifies
both respective terminals and is denoted by $\parallel$. With $P_b$ a
path with $b=1000$ edges, put
\begin{equation}
 \label{eq:graph}
 U=e_d\parallel\bigl(e_1\cdot(P_b\parallel P_b)\cdot e_2\bigr),
 \qquad
 H=H_4(1000,10)=e_a\cdot U^{(1)}\cdots U^{(k)}\cdot e_b,
 \qquad k=10.
\end{equation}
The $U^{(i)}$ are separate copies of $U$ and $e_a,e_b$ are terminal
edges. Figure~\ref{fig:gadget} shows the two levels of this
construction.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[line width=0.6pt,every node/.style={font=\footnotesize},
 point/.style={circle,fill,inner sep=1.6pt},
 unit/.style={rectangle,draw,minimum width=0.75cm,minimum height=0.47cm}]
 \node at (-0.55,0.85) {$H$};
 \draw (0,0.85)--(1.2,0.85) (1.95,0.85)--(2.35,0.85)
       (5.15,0.85)--(5.55,0.85) (6.30,0.85)--(7.50,0.85);
 \node[unit] at (1.575,0.85) {$U^{(1)}$};
 \node at (3.75,0.85) {$\cdots$};
 \node[unit] at (5.925,0.85) {$U^{(k)}$};
 \node[point,label=below:$\pi_0$] at (0,0.85) {};
 \node[point,label=below:$\pi_1$] at (7.5,0.85) {};
 \node[above] at (0.60,0.85) {$e_a$};
 \node[above] at (6.90,0.85) {$e_b$};
 \node at (-0.55,-1.15) {$U$};
 \draw (0,-1.15)--(7.5,-1.15) node[midway,above] {$e_d$};
 \draw (0,-1.15)--(1.30,-2.00) node[midway,below left] {$e_1$};
 \draw (6.20,-2.00)--(7.50,-1.15) node[midway,below right] {$e_2$};
 \draw (1.30,-2.00) .. controls (2.70,-1.58) and (4.80,-1.58) ..
       (6.20,-2.00) node[pos=.5,above] {$P_b$};
 \draw (1.30,-2.00) .. controls (2.70,-2.42) and (4.80,-2.42) ..
       (6.20,-2.00) node[pos=.5,below] {$P_b$};
 \node[point] at (0,-1.15) {};
 \node[point] at (7.50,-1.15) {};
 \node[point] at (1.30,-2.00) {};
 \node[point] at (6.20,-2.00) {};
\end{tikzpicture}
\caption{The replacement graph $H$ puts $k$ copies of $U$ between two
terminal edges. Each unit has a direct edge and a parallel branch
made of two long paths with a common connector at each end.}
\label{fig:gadget}
\end{figure}

Orient the two coordinate edges out of each vertex in their positive
coordinate directions. In the copy $H^g$ replacing the oriented edge
$g$, identify the terminals $\pi_0,\pi_1$ with its tail and head,
respectively. Embed the copies in thin strips along their original
edges, with all copy interiors disjoint. In the embedding of $U$
shown in Figure~\ref{fig:gadget}, one inner face lies between the
two paths and another lies between the direct edge and the upper
path with its connectors. Each is a disk. The remaining faces of
the resulting graph $G_L=T_L[H]$ are the $L^2$ original squares
with their boundaries extended along the corresponding sides of
the copies of $H$. They are also disks. Each terminal edge borders
the two extended square faces adjacent to its backbone edge, once
on each face, and lies on zero inner faces.

The gadget has $k(2b+3)+2=20032$ edges, so $G_L$ has $40064L^2$
edges. Its degree is at most four because the poles have degree one,
the unit poles have degree two within a unit, the connector junctions
have degree three, and all interior path vertices have degree two.
The face checks also have bounded weight. For example, each inner
face belongs to one copy of $H$ and every extended square uses four
copies, with boundary length at most $4[k(2b+3)+2]$.

Place a qubit on each edge, an $X$ check on each vertex star, and
a $Z$ check on each face boundary. Write $C^j(G_L;\F)$ for
cellular cochains, $\delta$ for the coboundary, $Z^1$ for its kernel
on $1$-cochains, and $B^1$ for its image from $0$-cochains. We identify
edge subsets with $1$-cochains, and addition with symmetric
difference. The $X$ and $Z$ checks commute by $\delta^2=0$. Under
independent $X$ noise let $e\in C^1(G_L;\F)$ have independent
edge coordinates equal to $1$ with probability $p$. Its syndrome is
$s=\delta e$. The corrections $\hat e$ having this syndrome are
precisely $e+Z^1(G_L;\F)$. A correction succeeds exactly when
$\hat e+e\in B^1(G_L;\F)$.

Since $G_L$ cellulates the torus, $H^1(G_L;\F)=Z^1/B^1$ has
dimension two. This is the space of logical $X$ operations modulo
$X$ stabilizers, so the code encodes two qubits. For purposes of
analysis, the actual error labels its own class by $0$. A class
$c\in H^1(G_L;\F)$ is the set $e+c+B^1$, where a representative
cocycle is used in this sum. The decoder only observes $s$.

\section{Ising weights for the four logical classes}
\label{sec:reduction}

For a fixed error configuration $e$, set $J_x=(-1)^{e_x}$ for each
edge $x$. If $c$ is represented by a cocycle, put
$J_x^{(c)}=J_x(-1)^{c_x}$. Write $Z_{G_L}(J',\beta)$ for the Ising
partition function with Boltzmann weights
$\exp(\beta\sum_{x=\{u,v\}}J'_x\sigma_u\sigma_v)$.
Write $W_{G_L}(J')$ for the minimum number of unsatisfied edges
and $n_{G_L}(J')$ for the number of minimizers modulo the global
spin flip. An edge is unsatisfied when $J'_x\sigma_u\sigma_v=-1$.

To see the decoding correspondence, represent spins as
$\sigma_v=(-1)^{h_v}$ with $h\in C^0(G_L;\F)$. Then
$E'=e+c+\delta h$ ranges over the logical class $c$, and each
correction is reached by exactly two spin fields because the graph
is connected. The weight $|E'|$ equals the number of unsatisfied
edges under $J^{(c)}$. With
\begin{equation}
 \label{eq:gamma}
 \gamma(p)=\tfrac12\log((1-p)/p),
\end{equation}
the conditional probability of $E'$ given $s$ is proportional to
$\exp(-2\gamma(p)|E'|)$. Thus
\begin{equation}
 \label{eq:class-correspondence}
 \Pp_p(c\mid s)\ \propto\ Z_{G_L}(J^{(c)},\gamma(p)),
 \qquad
 W_c=W_{G_L}(J^{(c)}), \qquad
 N_c=\one[W_c=\min_{c'}W_{c'}]\,n_{G_L}(J^{(c)}),
\end{equation}
where $W_c$ is the smallest error weight in class $c$.
Here the leftmost expression labels the four conditional probabilities
relative to the actual $e$, and their multiset depends only on $s$.

\subsection{Decimation and twists}

For a two-terminal graph $B$, let $Z_B(s_0,s_1)$ sum over
interior spins with terminal spins $s_0,s_1$ fixed. Global spin
flip gives $Z_B(s_0,s_1)=A_B\exp(K_Bs_0s_1)$, where
\[
 A_B=\sqrt{Z_B(+,+)Z_B(+,-)},\qquad
 K_B=\tfrac12\log\frac{Z_B(+,+)}{Z_B(+,-)} .
\]
All these quantities depend on the sign configuration and inverse
temperature. For an edge with sign $J$, $K=\beta J$. Multiplying
the two boundary partition functions for a parallel pair adds their
couplings. For a series pair, summing the junction spin gives
$2A_1A_2\cosh(K_1s_0+K_2s_1)$. Its constant and product terms in
$s_0s_1$ give $\tanh K=\tanh K_1\,\tanh K_2$.

For a backbone cocycle $a\in Z^1(T_L;\F)$, lift $a$ to the cochain
$\tilde a$ supported on $e_a^g$ for $g\in a$. Its parity on any
inner face is zero and its parity on an extended square is the
parity of $a$ on the original square. Thus $\tilde a$ is a
cocycle. To see that the lift preserves the class label, embed a
copy of the backbone by going through the direct edge of each
unit and both terminal edges. This copy represents the same two
torus generators as $T_L$, and $\tilde a$ pairs on each lifted
cycle with the value of $a$ on the original cycle. Pairing against
these generators determines the class. In particular,
$[a]\mapsto[\tilde a]$ is an isomorphism on $H^1$.

Flipping the sign of $e_a^g$ exchanges the two relative terminal
spin conditions for $H^g$ because this edge is the only edge incident
to $\pi_0$ within the gadget. It negates $K_{H^g}$ and preserves
$A_{H^g}$. The interiors of the copies are disjoint, so summing
their spins gives
\begin{equation}
 \label{eq:decimation}
 Z_{G_L}(J^{(\tilde a)},\beta)
 =\left(\prod_g A_g(\beta)\right) Z_{T_L}(K^a),
 \quad K^a_g=K_g(\beta)(-1)^{a_g}.
\end{equation}
On the right, the $K_g(\beta)=K_{H^g}(J|_{H^g},\beta)$ are
independent and identically distributed before the twist, and
$Z_{T_L}$ absorbs inverse temperature into the coupling.

\subsection{Minimum weights}

For fixed terminal product $s\in\{-1,1\}$, let $m_B(s)$ be the
fewest unsatisfied edges after minimizing over the interior. Put
$D_B=m_B(-1)-m_B(+1)$ and $M_B=\min_s m_B(s)$. The corresponding
minimum cost is $M_B+|D_B|\one[s\sgn D_B=-1]$. A terminal-edge
sign flip negates $D_B$ and fixes $M_B$ on each $H^g$ by the same
exchange of boundary conditions used above.

For fixed backbone spin field $(-1)^h$, put $A=a+\delta h$.
The gadget on edge $g$ incurs cost above $M_g$ if it is forced into
its higher-cost terminal orientation. For $D_g\ge 0$ this excess
is $D_g\one[g\in A]$. For $D_g<0$ it is
$|D_g|\one[g\notin A]=|D_g|+D_g\one[g\in A]$. Hence
\begin{equation}
 \label{eq:energy-reduction}
 W_{G_L}(J^{(\tilde a)})
 =\sum_g M_g+\sum_{g:D_g<0}|D_g|
   +\min_{A\in a+B^1(T_L;\F)} D(A),
 \qquad D(A)=\sum_{g\in A}D_g .
\end{equation}
Here $D_g=D_{H^g}$, with the independent gadget law evaluated
in Appendix~\ref{app:gadget}.

\subsection{Wall representation and counting}

With $K(A)=\sum_{g\in A}K_g$, the Ising weight of $(-1)^h$
under $K^a$ is $\exp(\sum_gK_g-2K(a+\delta h))$. The map to
$A=a+\delta h$ is two-to-one. In particular, the posterior
probability of the class $[a]$ of a sample from the conditional
error distribution is
\begin{equation}
 \label{eq:wall-posterior}
 \mu_K\big(a+B^1(T_L;\F)\big),\qquad
 \mu_K(A)=\frac{e^{-2K(A)}}{\sum_{A'\in Z^1(T_L;\F)} e^{-2K(A')}},
 \quad A\in Z^1(T_L;\F),\quad K_g=K_g(\gamma(p)).
\end{equation}
We have used \eqref{eq:class-correspondence} and
\eqref{eq:decimation} to cancel factors common to all four classes.
A backbone cocycle is an even subgraph of the dual torus, so it
splits into edge-disjoint simple dual cycles. Its cohomology class
is the sum of the dual cycles' classes under duality.

Call a primal or dual cycle \emph{winding} if it represents a
nonzero $\F$-homology class on the torus. A winding simple cycle
has length at least $L$, since its lift to the square lattice
has endpoints separated by a nonzero multiple of $L$ in at least
one coordinate. The number of simple cycles of length $\ell$
is at most $4L^2 3^{\ell-1}$ on either graph. Indeed, there are
$L^2$ choices of starting vertex, four choices for the first
step and at most three choices for each later step. Counting each
cycle multiple times only increases the estimate. Consequently,
for $0\le w<1/3$,
\begin{equation}
 \label{eq:counting}
 \sum_{C\text{ simple winding}} w^{|C|}
 \ \le\ S_L(w):=\frac43 L^2\frac{(3w)^L}{1-3w}
 \ \xrightarrow[L\to\infty]{}\ 0 .
\end{equation}

\section{Posterior mass of winding walls}
\label{sec:posterior}

At the channel temperature, the posterior probability that an
independent conditional sample belongs to an incorrect class is the
probability under \eqref{eq:wall-posterior} of a nontrivial wall.
We can bound this probability for a fixed disorder field by removing
a winding cycle from the wall.

\begin{proposition}
\label{prop:ML}
Let $v(p)=\E_p e^{-K_H(\gamma(p))}$. If $3v(p_*)<1$ for
$p_*\in(0,1/2)$, then for every $0<p\le p_*$,
\[
 \Pp_p(\ML\text{ fails})\le S_L(v(p_*)).
\]
In particular this bound applies at and below $p_*=3/2500$.
\end{proposition}

\begin{proof}
Fix $K$ and a simple dual cycle $C$. For every wall $A$ containing
$C$, removing $C$ leaves a cocycle, since addition by $C$ preserves
even dual degree. This removal is injective on the set of walls
containing $C$. The weight of $A$ is the weight of $A\setminus C$
times $e^{-2K(C)}$. Thus
\[
  \mu_K(A\supseteq C)\le \min(1,e^{-2K(C)})\le e^{-K(C)} .
\]
If a wall has nontrivial cohomology class, its cycle decomposition
contains a winding cycle. We sum the last bound over such cycles,
then average over the disorder. Independence gives
$\E_p e^{-K(C)}=v(p)^{|C|}$. Equation~\eqref{eq:counting} now
bounds the failure probability of the conditional sampler by
$S_L(v(p))$ when $3v(p)<1$. The maximum-likelihood rule has the
highest conditional success probability among all decoders, so its
failure probability obeys the same bound.

For $p<p_*$, sample independent additional noise $e'$ at rate
$r=(p_*-p)/(1-2p)$. The decoder can add $\delta e'$ to the
observed syndrome, apply the rate-$p_*$ maximum-likelihood rule
and add $e'$ to its output. This procedure has exactly the
rate-$p_*$ failure probability, since its residual error equals
the residual error of the rate-$p_*$ rule acting on $e+e'$, which
has independent bit flips of rate $p_*$. Optimality at rate $p$
therefore transfers the rate-$p_*$ upper bound to rate $p$.

Appendices~\ref{app:gadget} and \ref{app:bounds} give
$v(3/2500)<\vMLBound<1/3$.
\end{proof}

\section{Zero-cost twists and class-uniform decoding}
\label{sec:class}

Let $N=\{g:D_g\ne0\}$ be the set of backbone edges on which the
two terminal orientations have different minimum costs. Any
cocycle supported outside $N$ changes the class of a wall while
preserving $D(A)$ in \eqref{eq:energy-reduction}. The needed
cocycles exist if $N$ contains no winding primal cycle.

\begin{lemma}
\label{lem:avoid}
Suppose the subgraph of $T_L$ with edge set $N$ contains no winding
simple cycle. Every cohomology class of $T_L$ then has a representative
that vanishes on $N$.
\end{lemma}

\begin{proof}
Take a cocycle $a$. Every cycle of the subgraph decomposes into
simple cycles and hence is a boundary in $T_L$ under the
hypothesis. Since $\delta a=0$, the restriction of $a$ to $N$
evaluates to zero on every such cycle. Choose a spanning forest
of the subgraph, and on each component define a vertex cochain
$h$ by summing $a$ along the forest path from a root. On forest
edges $\delta h$ agrees with $a$, and adding a nonforest edge
forms a cycle along which $a$ sums to zero. Hence the agreement
holds on every edge of $N$, and $a+\delta h$ is the desired
representative.
\end{proof}

\begin{proposition}
\label{prop:class}
Let $P_3(p)$ be the cancellation probability of a unit, computed
in Appendix~\ref{app:gadget}, and set $\rho(p)=(1-P_3(p))^k$.
For $p\in[13/25000,1/2)$, the probability that the global
minimum weight is absent from some class is at most
$S_L(\rho(p))$. In the same range,
\[
 \left|\Pp_p(\mathcal D_{\mathrm{cl}}\text{ fails})-\frac34\right|
 \le S_L(\rho(p))
 \le S_L(\rho(13/25000)).
\]
\end{proposition}

\begin{proof}
When $N$ contains no winding simple cycle, choose for each
class $c$ a representative $A_c$ from Lemma~\ref{lem:avoid}.
Addition by $A_c$ maps $B^1(T_L;\F)$ bijectively to the walls
in class $c$ and preserves $D(A)$. Equation~\eqref{eq:energy-reduction}
then gives the same minimum weight in all four classes.

An edge belongs to $N$ exactly when no unit in its copy of $H$
cancels, by \eqref{eq:DH}. Thus $N$ has independent edge indicators
with probability $\rho(p)$. The monotonicity in
Appendix~\ref{app:gadget} and the bound in Appendix~\ref{app:bounds}
give $\rho(p)\le\rho(13/25000)<\rhoClassBound<1/3$.
Equation~\eqref{eq:counting} bounds the chance that $N$ contains
a winding cycle by $S_L(\rho(p))$.

On the event of a four-way tie, the class-uniform rule succeeds
with probability exactly $1/4$ conditional on the actual error.
The contribution of its complement to the difference from the
limit $3/4$ has magnitude at most the probability of that complement.
\end{proof}

If a minimum-weight rule chooses a maximum-likelihood class
whenever that class attains the global minimum weight, its failure
probability is at most the sum of the maximum-likelihood failure
probability and the probability that some class lacks a
minimum-weight error. Propositions~\ref{prop:ML} and
\ref{prop:class} bound both terms throughout the separation
interval in Theorem~\ref{thm:main}.

\section{Asymptotic equality of counts and uniform-sampling failure}
\label{sec:counts}

A four-way tie in minimum weights suffices for class-uniform
failure. Error-uniform decoding also weights each class by its
number of minimizers. We use the signed Edwards--Sokal expansion and
bond domination in \cite[Appendix~C.4]{PeiGadget} to compare the
partition functions of the four twists at finite temperature, then
take the zero-temperature limit at fixed $L$ and disorder.

\begin{lemma}[Signed bond expansion]
\label{lem:ES}
Let $K\in\mathbb R^{E(T_L)}$ and put $r_g=1-e^{-2|K_g|}$. Let
$\Phi_r$ denote the independent bond measure with open-edge
probabilities $r_g$. Write $\mathcal W$ for the event that the
open primal graph contains a winding simple cycle. Then for every
pair of cocycles $a,a'$,
\[
 \frac{Z_{T_L}(K^a)}{Z_{T_L}(K^{a'})}\ \ge\
 1-\Phi_r(\mathcal W).
\]
\end{lemma}

\begin{proof}
For $s=\pm1$ write
$e^{K_gs}=e^{|K_g|}[(1-r_g)+r_g\one[s=\sgn K_g]]$,
assigning either sign when $K_g=0$. Expanding the product of
these terms gives
\[
 Z_{T_L}(K^a)
 = e^{\sum_g|K_g|}
   \sum_\omega \Phi_r(\omega)\,2^{k(\omega)}
   \one[\text{all open constraints for }K^a\text{ are compatible}],
\]
where $\omega$ is the open-edge set and $k(\omega)$ counts its
connected components including isolated vertices. To justify the
factor, choose a spin at one vertex of each component and propagate
it along the open edges. This construction is consistent exactly
when the signs multiply to $+1$ along every open cycle.

If $\omega\notin\mathcal W$, each open cycle is a boundary and
has zero pairing with $a$. Its sign product is therefore
independent of the twist. Up to the common exponential factor,
write the partition function as $T+R_a$, with $T$ the same sum
over $\omega\notin\mathcal W$ for all twists and $R_a\ge0$. If
$\nu_{a'}$ is the normalized measure defined by the sum with
twist $a'$, then
\[
 \frac{T+R_a}{T+R_{a'}}\ \ge\ \frac{T}{T+R_{a'}}
 = 1-\nu_{a'}(\mathcal W).
\]
Given any configuration of the other edges with positive
$\nu_{a'}$ probability, opening $g$ either violates compatibility,
keeps the component count fixed, or merges two components. The
conditional odds of opening $g$ in the three cases are
$0$, $r_g/(1-r_g)$, and $r_g/[2(1-r_g)]$, respectively.
Thus the conditional probability of opening is at most $r_g$.
The same bound holds given only a subset of the other edges,
by averaging the full conditional probability. Revealing edges
in succession with common uniform random variables therefore
couples $\nu_{a'}$ below $\Phi_r$. The event $\mathcal W$ is
increasing, which proves the claim.
\end{proof}

For the decimated coupling $K_g(\beta)$, write $n_g$ for the number
of cancelling units in the copy on edge $g$. Appendix~\ref{app:gadget}
gives $\lim_{\beta\to\infty}|\tanh K_g(\beta)|=3^{-n_g}$. Hence
its open-edge parameter satisfies
\begin{equation}
 \label{eq:rfrozen}
 r_g(\beta)=\frac{2|\tanh K_g(\beta)|}{1+|\tanh K_g(\beta)|}
 \ \longrightarrow\ r_g^\infty:=\frac{2}{3^{n_g}+1}.
\end{equation}

\begin{proof}[Proof of the convergence statements in Theorem~\ref{thm:counts}]
For fixed $L$ and $J$, put $\epsilon_J=\Phi_{r^\infty}(\mathcal W)$.
The map from edge probabilities to the probability of
$\mathcal W$ is a finite multilinear polynomial and is continuous,
including at any parameters equal to one. Equations
\eqref{eq:decimation} and \eqref{eq:rfrozen} and
Lemma~\ref{lem:ES} give
\[
 \liminf_{\beta\to\infty}
 \frac{Z_{G_L}(J^{(\tilde a)},\beta)}
      {Z_{G_L}(J^{(\tilde a')},\beta)}
 \ \ge\ 1-\epsilon_J .
\]
On the other hand, the leading contribution to any fixed finite
partition function is its ground-state term. For $c=[a]$,
\[
 Z_{G_L}(J^{(\tilde a)},\beta)
 = 2n_{G_L}(J^{(\tilde a)})
   e^{\beta(|E(G_L)|-2W_c)}(1+o(1)).
\]
If $\epsilon_J<1$, comparing the two directions of every ratio
shows that the $W_c$ are all equal. Their ground-state counts are
then the $N_c$ from \eqref{eq:class-correspondence}, and satisfy
\[
 1-\epsilon_J\le\frac{N_c}{N_{c'}}
 \le\frac1{1-\epsilon_J}.
\]
In particular, $R_L\le \epsilon_J/(1-\epsilon_J)$ when
$\epsilon_J<1$.

The variables $n_g$ are independent with the binomial law
$\operatorname{Bin}(k,P_3(p))$. Averaging $\Phi_{r^\infty}$
over $J$ yields the product measure with common parameter
\begin{equation}
 \label{eq:rbar}
 \bar r_\infty(p)=
 \sum_{j=0}^k \binom{k}{j}P_3(p)^j(1-P_3(p))^{k-j}
 \frac{2}{3^j+1}.
\end{equation}
Indeed, for every fixed open-edge pattern the conditional
probability is a product, and independence across gadgets
factors its expectation. Increasing $p$ increases $P_3(p)$,
so a coupling of the $k$ Bernoulli trials orders the resulting
binomial variables increasingly. Since $2/(3^j+1)$ decreases
in $j$, $\bar r_\infty(p)$ decreases in $p$. For
$p\in[11/10000,1/2)$ the estimate in Appendix~\ref{app:bounds}
gives
\[
 \E_p\epsilon_J
 =\Phi_{\bar r_\infty(p)}(\mathcal W)
 \le S_L(\bar r_\infty(p))
 \le S_L(\bar r_\infty(11/10000)),
 \qquad \bar r_\infty(11/10000)<\rErrorBound<1/3 .
\]
Therefore $\epsilon_J\to0$ in probability by Markov's inequality.
The ratio bound proves $R_L\to0$ in probability, including the
vanishing probability of a zero count under the convention in
Theorem~\ref{thm:counts}.

Conditioned on $J$, the error-uniform rule selects the true
class with probability $N_0/\sum_c N_c$. On the event $\epsilon_J<1$ it lies between
$(1-\epsilon_J)/(4-\epsilon_J)$ and $1/(4-3\epsilon_J)$ by
the ratio bounds. It converges in probability to $1/4$ and is
in $[0,1]$, so its expectation converges to $1/4$.
\end{proof}

\section{Minimum-weight decoding at low noise}
\label{sec:low}

When the rate is sufficiently small, the true logical class
has strictly smaller minimum weight than the other three
with high probability. The same cycle count now applies to
dual cycles whose signed energy difference is nonpositive.

\begin{proposition}
\label{prop:low}
For every fixed $0<p\le 1/5000$, the probability that some class
$c\ne0$ satisfies $W_c\le W_0$ is at most $S_L(g(1/5000))$,
where
\begin{equation}
 \label{eq:cher-envelope}
 g(p)=(1-\rho(p))(1-1/18)+1/18+18\,\eta(p),
 \qquad \eta(p)=\frac{1-(1-2p)^{k+2}}2.
\end{equation}
Here $3g(1/5000)<\gLowBound<1$. As a result, every
minimum-weight decoder succeeds with probability tending to one.
\end{proposition}

\begin{proof}
On the event that some $W_c\le W_0$ for $c\ne0$, choose a global
minimizer of $D(A)$ among all cocycles with nonzero class. By
\eqref{eq:energy-reduction}, it can be chosen to minimize $D(A)$
over all classes. Split it into edge-disjoint simple dual cycles.
If one of these cycles $C$ had $D(C)>0$, removing it would lower
the total cost and leave a cocycle. Thus each constituent cycle
has $D(C)\le0$, and one of them winds because the minimizer has
nonzero class.

For a fixed cycle $C$, the Chernoff bound with $e^t=18$ and
independence give
\[
 \Pp_p(D(C)\le0)\ \le\ \big(\E_p e^{-tD_g}\big)^{|C|}.
\]
The law \eqref{eq:DH} gives
$\Pp_p(D_g=0)=1-\rho(p)$ and $\Pp_p(D_g=-1)\le\eta(p)$.
Bounding $\Pp_p(D_g=1)\le\rho(p)$ shows that
$\E_p e^{-tD_g}\le g(p)$. Both $1-\rho(p)$ and $\eta(p)$
increase with $p$, so $g(p)\le g(1/5000)$. The numerical
bound is verified in Appendix~\ref{app:bounds}. Summing over
possible cycles using \eqref{eq:counting} proves the probability
estimate. Off that event every minimizer belongs to the true
class.
\end{proof}

Propositions~\ref{prop:ML}, \ref{prop:class} and \ref{prop:low}
give the limits and threshold bounds in Theorem~\ref{thm:main}.
Proposition~\ref{prop:low} also gives the lower threshold bound in
Theorem~\ref{thm:counts}, while error-uniform failure at $11/10000$
gives its upper threshold bound. Proposition~\ref{prop:ML} applies
throughout the overlap of both uniform-rule failure intervals.

\section{Repeated syndrome measurements}
\label{sec:repeated}

The exact inner readouts let us use the two-terminal calculation in
each round. The effective spatial edges then meet the temporal edges
at the extended squares, where the measurements can be noisy.

\subsection{Reduction to even subgraphs}
\label{sec:spacetime-reduction}

Write $e_t$ for the data increment in round $t$ and $E_t=\sum_{j\le t}e_j$
for the accumulated error. Write $m_t$ for the extended-square
measurement flips, extended by zero on inner faces, with $m_0=m_T=0$.
The readout is $r_t=\delta E_t+m_t$, with $E_0=r_0=0$.
For a consistent candidate history $(e',m')$ define
$f_t=e_t+e'_t$ and $n_t=m_t+m'_t$. Equality of the readout differences
$r_t+r_{t-1}$ is equivalent to
\begin{equation}
\label{eq:history-differences}
 \delta f_t=0\ \text{on inner faces},\qquad
 \delta f_t=n_t+n_{t-1}\ \text{on extended squares},\qquad n_0=n_T=0.
\end{equation}
In a copy $H^g$ the first condition makes the dual degree of
$f_t|_{H^g}$ even at every inner face. The two extended squares
beside $g$ therefore receive equal degree parity from this copy.
Write $\varphi_t(g)\in\F$ for that common parity. The second
condition of \eqref{eq:history-differences} becomes
$\delta\varphi_t=n_t+n_{t-1}$ on the backbone squares.

To parametrize the cochains realizing a prescribed parity, view $H$
as a plane graph with one exterior face and $2k$ inner faces.
The $2k$ inner-face constraints are independent. A nonempty sum of
their boundaries contains an edge crossing from the selected faces
to their complement, since the plane dual is connected and the
exterior face is outside the selection. Euler's formula yields
$|E(H)|=|V(H)|+2k-1$, so zero-inner-syndrome cochains have dimension
$|V(H)|-1$. They are exactly the vertex coboundaries, which have
this dimension and satisfy the constraints. The parity of such a
coboundary $\delta h$ is $h(\pi_0)+h(\pi_1)$. Indeed, the side of
the exterior boundary next to either extended square connects the
terminals, so evaluation of $\delta h$ there telescopes. Equivalently
$\delta\one_{\pi_0}=e_a$ as an edge cochain, with parity one.
It follows that the full set of gadget differences realizing parity
$\varphi$ is
\begin{equation}
\label{eq:local-history-coset}
 \varphi\,e_a+\{\delta h:h(\pi_0)=h(\pi_1)=0\}.
\end{equation}
Equal terminal values can always be set to zero by adding a constant
to $h$. With that convention each choice of $h$ in
\eqref{eq:local-history-coset} is unique for a given difference.

Let $\Gamma$ be the dual square torus crossed with the path of
times $1,\ldots,T$. Its spatial edge $(g,t)$ joins the two squares
beside $g$ at time $t$. Its temporal edge $(S,t)$ joins square $S$
at times $t$ and $t+1$, for $1\le t<T$. In the dual graph
$\Gamma$ take the edge set
\[
 W=\{(g,t):\varphi_t(g)=1\}\ \cup\
   \{(S,t):n_t(S)=1\}.
\]
The square conditions of \eqref{eq:history-differences} say that
every dual vertex of $W$ has even degree. Conversely every even
subgraph, together with one choice of interior $h$ for each copy
and round, determines a consistent history by
\eqref{eq:local-history-coset}. A coboundary at a shared terminal
changes the spatial parities along the dual plaquette around that
vertex. Such changes are already included in the choice of $W$.

The spatial projection $\pi(W)=\sum_t\varphi_t$ is a cocycle on
$T_L$ because the temporal terms telescope and $n_0=n_T=0$.
Each of the interior coboundaries in
\eqref{eq:local-history-coset} extends by zero to a global
coboundary. Thus the final residual class $[\sum_t f_t]$ is the
lift of $[\pi(W)]$ under the isomorphism of
Section~\ref{sec:reduction}. A history has the correct final
class exactly when $[\pi(W)]=0$.

\subsection{Posterior weights and optimal history costs}

Use the actual increments and measurement errors as a reference
for labeling all consistent histories. Given the observed
readouts, the probability of a candidate is proportional to
$\exp(-2\gamma(p)\sum_t|e'_t|-2\gamma(q)\sum_{t<T}|m'_t|)$.
At a prescribed spatial parity, summing over the interior
coboundaries in \eqref{eq:local-history-coset} gives the local
partition function with terminal product $(-1)^\varphi$.
Hence the ratio between parity one and zero is $e^{-2K_{g,t}}$,
where $K_{g,t}$ is the coupling of $H^g$ at $\gamma(p)$ with
edge signs $(-1)^{e_t|_{H^g}}$, as in
\eqref{eq:decimation}. For a temporal edge the corresponding
ratio is $e^{-2K^\tau_{S,t}}$, where
$K^\tau_{S,t}=\gamma(q)(-1)^{m_t(S)}$.
On even subgraphs the conditional sampler, expressed relative
to the reference history, therefore has distribution
\begin{equation}
\label{eq:history-posterior}
 \mu(W)=\frac{e^{-2K(W)}}{\sum_{W'\ \mathrm{even}}e^{-2K(W')}},
 \qquad K(W)=\sum_{(g,t)\in W}K_{g,t}+\sum_{(S,t)\in W}K^\tau_{S,t}.
\end{equation}
The spatial couplings are independent over copies and rounds, with
$\E e^{-K_{g,t}}=v(p)$ from Appendix~\ref{app:gadget}.
The temporal couplings are independent of the spatial couplings
and of each other. Their corresponding moment is
\begin{equation}
\label{eq:temporal-moment}
 b(q):=\E e^{-K^\tau_{S,t}}=(1-q)\sqrt{\frac{q}{1-q}}
                  +q\sqrt{\frac{1-q}{q}}=2\sqrt{q(1-q)}.
\end{equation}

Minimizing over the interior instead of summing gives an additive
cost. Relative to the optimum for $W=\varnothing$, the minimum
negative log-probability at fixed $W$ differs by
\begin{equation}
\label{eq:history-cost}
 \mathcal C(W)=2\gamma(p)\sum_{(g,t)\in W}D_{g,t}
        +2\gamma(q)\sum_{(S,t)\in W}(-1)^{m_t(S)}.
\end{equation}
Here $D_{g,t}=D_{H^g}$ with the same signs as for $K_{g,t}$, and
\eqref{eq:DH} gives independent variables in $\{-1,0,1\}$ with
$\Pp(D_{g,t}\ne0)=\rho(p)$ and $\Pp(D_{g,t}=-1)\le\eta(p)$.
Equation~\eqref{eq:history-cost} follows from the definition
$D_H=m_H(-1)-m_H(+1)$ of the difference in local minima.
In particular, every most probable history minimizes within
each copy at its own spatial parity.

\subsection{Counting cycles with a winding projection}
\label{sec:spacetime-count}

Give spatial edges weight $x\ge0$ and temporal edges weight $y\ge0$.
Set $r(x,y)=\max(3x+2y,4x+y)$. For a cycle $C$ let $s(C)$ and
$\tau(C)$ count its spatial and temporal edges. When $r(x,y)<1$,
\begin{equation}
\label{eq:history-count}
 \Sigma_L(x,y):=
 \sum_{\substack{C\ \mathrm{simple\ cycle\ of}\ \Gamma\\ {}[\pi(C)]\ne0}}
   x^{s(C)}y^{\tau(C)}
 \ \le\ L^2T(4x+2y)\frac{r(x,y)^{L-1}}{1-r(x,y)}.
\end{equation}
The spatial projection of a closed walk in $\Gamma$ is a closed walk
on the dual torus after omitting temporal steps. A nonzero
$\F$-homology class requires a nonzero displacement in the lift
to the square lattice, so $s(C)\ge L$. From any start in $\Gamma$,
the sum of first-step weights is at most $4x+2y$. A nonbacktracking
walk ending with a spatial step can next take at most three
spatial and two temporal steps. One ending with a temporal
step can take at most four spatial and one temporal step.
These maxima bound the weight of continuations per unit weight
of the preceding walk by $r(x,y)$. Summing over all lengths
at least $L$ and the $L^2T$ starts bounds the cycle sum, since
each simple cycle is a nonbacktracking closed walk.

\subsection{Maximum likelihood}

Fix the reference history and a simple cycle $C$ in $\Gamma$.
Removing $C$ from any even subgraph containing it preserves
even degree. The map is injective, and its ratio of original to
reduced weights is $e^{-2K(C)}$. Equation~\eqref{eq:history-posterior}
then gives $\mu(W\supseteq C)\le\min(1,e^{-2K(C)})\le e^{-K(C)}$.
If the conditional sampler fails, its even subgraph has a nontrivial
projection and hence some simple cycle in an edge-disjoint
decomposition has nontrivial projection. Summing over cycles and
averaging over the independent disorder on their distinct edges
gives failure probability at most $\Sigma_L(v(p),b(q))$. Conditional
on the readouts, maximum likelihood maximizes the chance of a
correct final class, so its failure probability obeys the same bound.

Put $p_*=3/2500$ and $q_*=1/2000$. The bounds in
Appendix~\ref{app:repeated-bounds} give $r(v(p_*),b(q_*))<0.993$
and $4v(p_*)+2b(q_*)<1.04$. By \eqref{eq:history-count}, the failure
probability at $(p_*,q_*)$ is bounded by
\[
 L^2T\,\frac{1.04(0.993)^{L-1}}{0.007},
\]
which tends to zero under the growth condition.

For smaller $p$ and $q$, the decoder can simulate the
$(p_*,q_*)$ experiment on the observed readouts. Draw independent
artificial data increments $u_t$ at rate $(p_*-p)/(1-2p)$ and
add $\delta\sum_{j\le t}u_j$ to the entire readout in round $t$.
Independently flip each prefinal extended-square readout at rate
$(q_*-q)/(1-2q)$. The resulting readouts have the $(p_*,q_*)$ law,
with data increments $e_t+u_t$. Run the $(p_*,q_*)$ decoder and
add $\sum_t u_t$ to its correction. This preserves the final residual
and gives exactly its failure probability. Optimality at $(p,q)$
therefore transfers the upper bound.

\subsection{Four-way ties from one round}

Consider the backbone subgraph with edge set
$N_1=\{g:D_{g,1}\ne0\}$. Its edges occur independently with
probability $\rho(p)$. For $p\ge13/25000$ in the stated range,
Appendix~\ref{app:gadget} gives $\rho(p)\le\rho(13/25000)$,
and Appendix~\ref{app:repeated-bounds} gives
$\rho(13/25000)<0.330<1/3$. Equation~\eqref{eq:counting}
bounds the probability that $N_1$ contains a winding primal cycle
by $S_L(\rho(13/25000))$. On the complementary event,
Lemma~\ref{lem:avoid} gives a cocycle $A_c$ disjoint from $N_1$
for each backbone class $c$.

Start with any most probable history. Add $A_c$ to its round-one
spatial parities and choose minimizing interiors for the new
parities. The spatial change is an even dual subgraph within
that round, so all readouts remain consistent. Its edges have
$D_{g,1}=0$, so \eqref{eq:history-cost} is unchanged. This
construction leaves the measurement errors and data in the other
rounds as they were. The new history is most probable and its
final class is shifted by $c$. Thus all four final classes contain
most probable histories on this event.

Uniform sampling among the maximizing classes succeeds conditionally
with probability $1/4$ whenever all four are represented. Consequently
\begin{equation}
\label{eq:repeated-tie-bound}
 \left|\Pp_{p,q}(\MPH_{\rm cl}\text{ fails})-\frac34\right|
 \le S_L(\rho(13/25000))\longrightarrow0 .
\end{equation}
This bound is independent of $q$ and $T$. At $q=0$, all admissible
histories have zero measurement flips and the same parity change
gives the four-way tie.

\subsection{Success of every history tie rule at low noise}

If any most probable history has the wrong final class, its
even subgraph $W$ minimizes $\mathcal C$ and has a nontrivial
projection. Decompose $W$ into edge-disjoint simple cycles.
Removing a cycle of positive cost would improve the history
cost, so every cycle in the decomposition has nonpositive cost.
At least one of them has nontrivial projection.

By Markov's inequality applied to $e^{-\mathcal C(C)/2}$,
independence of the cost terms gives
\[
 \Pp_{p,q}(\mathcal C(C)\le0)\le
       \alpha(p)^{s(C)}b(q)^{\tau(C)},\qquad
 \alpha(p)=\E_p e^{-\gamma(p)D_{g,t}}.
\]
Using $\Pp(D=0)=1-\rho(p)$, $\Pp(D=1)\le1$ and
$\Pp(D=-1)\le\eta(p)\le12p$ gives
\begin{equation}
\label{eq:history-alpha}
 \alpha(p)\le\bar\alpha(p)
   :=1-\rho(p)+\sqrt{\frac{p}{1-p}}+12\sqrt{p(1-p)}.
\end{equation}
The inequality $\eta(p)\le12p$ follows because an odd count of
bit flips among the $k+2=12$ indicated edges in
Appendix~\ref{app:gadget} requires at least one flip. Each term in
$\bar\alpha$ increases on $(0,1/2)$, including $1-\rho(p)$ by
Appendix~\ref{app:gadget}, and $b(q)$ increases on that interval.
Appendix~\ref{app:repeated-bounds} gives
$r(\bar\alpha(1/9000),b(1/2000))<0.9825$. Summing over nontrivial
cycles and applying \eqref{eq:history-count} proves vanishing
failure for every history tie rule under the theorem's growth
condition and low-noise bounds. This completes
Theorem~\ref{thm:repeated}.

\section{Discussion}
\label{sec:discussion}

In each replacement graph, a single cancelling unit eliminates
the energy cost of changing the relative terminal orientation.
The ground-state counts of the two orientations of that unit
still differ by a factor of two. The series composition reduces
the influence of this multiplicity imbalance: with $j$
cancellations, the limiting terminal correlation has magnitude
$3^{-j}$. These are separate effects on the effective model.
The first lets winding walls be supported entirely on edges of
zero energy difference. The second controls how much the counts
can differ between global sectors even on those edges. The
Boltzmann weights at the channel temperature retain enough of
the disorder information for the posterior to concentrate on
the true class.

With repeated measurements, the exact inner checks are what allow
each round to retain the same local coupling and minimum cost.
The temporal edges describe prefinal readout flips on the extended
squares in a phenomenological model. Noise on inner readouts would
add temporal edges at inner dual vertices and invalidate the
reduction to one parity per replacement graph and round. The
threshold bounds also use this specific geometry. Vertex checks
have weight at most four, some face checks follow long paths, and
the number of physical qubits per backbone cell is large and fixed.

For a single perfect syndrome the two uniform rules are over
logical classes and over individual minimum-weight errors. With
repeated measurements the separation is for uniform sampling over
final classes of maximum-probability histories. Uniform sampling
over individual histories would weight these classes by their
counts, and the four-way tie argument controls only which classes
are represented. In both models, posterior-based tie resolution
succeeds in the separation interval because all four classes
contain minimizers with probability tending to one.

\paragraph{Data availability.}
The finite expressions for the perfect-syndrome results are
given in Appendices~\ref{app:gadget} and~\ref{app:bounds}.
The original software archive,
\texttt{pei-2026-uniform-decoding-certificates.zip},
contains standard-library Python verifiers, their expected outputs
and a map from the numbered results to those outputs. It archives
source commit \texttt{a1e310222dbc9a9ce5b38b5ac794bbdb090097ad}.
That software record is
\href{https://doi.org/10.5281/zenodo.24301968}{doi:10.5281/zenodo.24301968}
(version 1.0.0).
For the repeated-round result, Appendix~\ref{app:repeated-bounds}
gives the exact comparisons, and this version's manuscript source
archive includes \texttt{check-repeated.py} and its expected output.

\appendix
\section{The finite gadget law}
\label{app:gadget}

All sign variables below come from independent edge errors of rate
$p$. Let $\vartheta=1-2p$ and $\theta=\tanh\beta$. In a given unit,
write $s_d,s_1,s_2$ for the signs on its direct edge and connectors,
and $c_1,c_2$ for the sign products of its two paths. The five
variables are independent and $\E c_i=\vartheta^b$, since each path
has $b$ edges. Hence
\[
 q:=\Pp(c_i=-1)=\frac{1-\vartheta^b}{2},\qquad
 a:=\Pp(s_ds_1s_2=+1)=\frac{1+\vartheta^3}{2}.
\]
The formulas for this gadget also appear in
\cite[Proposition~9.3 and Appendix~C]{PeiGadget}. We give the
derivation for use at both temperatures.

\subsection{Unit couplings at finite temperature}

A path has $\tanh K=c_i\theta^b$ by the series rule. Write
$\kappa=\atanh(\theta^b)$, so the two paths in parallel have
coupling $(c_1+c_2)\kappa$. Putting the two connectors in series
with them and adding the direct edge in parallel gives
\begin{equation}
 \label{eq:unit-coupling}
 K_U=\beta s_d + s_1s_2\,\atanh\bigl(\theta^2\tanh((c_1+c_2)\kappa)\bigr).
\end{equation}
The magnitude of the second summand is zero when $c_1\ne c_2$.
When $c_1=c_2=\varepsilon$, it has sign $s_1s_2\varepsilon$ and
magnitude $\kappa_2=\atanh\tau$, where
\[
 \tau=\theta^2\tanh(2\kappa)=\frac{2\theta^{b+2}}{1+\theta^{2b}} .
\]
Since $\tau<\theta$ for $0<\beta<\infty$, we have
$\kappa_2<\beta$. The sign of $K_U$ is consequently $s_d$ in
every case. With $\varepsilon$ the common path sign, we say
that the unit \emph{cancels} when $s_ds_1s_2\varepsilon=-1$.
The three possible magnitudes $|\tanh K_U|$ and their probabilities
are
\begin{equation}
 \label{eq:unit-law}
 \begin{array}{c|c|c}
  i & m_i & P_i\\ \hline
  1 & \theta & 2q(1-q)\\
  2 & \tanh(\beta+\kappa_2) & (1-q)^2a+q^2(1-a)\\
  3 & \tanh(\beta-\kappa_2) & (1-q)^2(1-a)+q^2a .
 \end{array}
\end{equation}
For instance, cancellation with two positive paths requires
$s_ds_1s_2=-1$, and cancellation with two negative paths requires
$s_ds_1s_2=+1$. Their two probabilities add to $P_3$.

By the series rule applied to the $k$ independent units and the
two terminal edges, the law of $|\tanh K_H|$ has values
\begin{equation}
 \label{eq:mixture}
 x_{\mathbf n}=\theta^2\prod_{i=1}^3 m_i^{n_i},\qquad
 w_{\mathbf n}=\frac{k!}{n_1!n_2!n_3!}\prod_{i=1}^3 P_i^{n_i},
 \qquad n_1+n_2+n_3=k .
\end{equation}
There are $\binom{k+2}{2}=66$ terms in this mixture.

\subsection{The sign law at the channel temperature}

At $\beta=\gamma(p)$, the probability of a sign configuration on
$H$ is
\[
 \Pp_p(J)=\frac{\exp(\gamma(p)\sum_x J_x)}
                 {(2\cosh\gamma(p))^{|E(H)|}}.
\]
Partition the sign configurations into orbits under vertex
gauge transformations that fix both poles. Such a transformation
has a sign $\xi_v$ at each vertex, with $\xi_{\pi_0}=\xi_{\pi_1}=1$,
and sends $J_{\{u,v\}}$ to $J_{\{u,v\}}\xi_u\xi_v$. The
action is free because $H$ is connected and a transformation
fixing all edge signs would be constant on vertices. It
preserves $A_H$ and $K_H$ by the spin change of variables.
The total probability of the orbit of $J$ is therefore
\[
 \frac{Z_H(+,+;J,\gamma(p))}
 {(2\cosh\gamma(p))^{|E(H)|}}.
\]
Flipping the sign of $e_a$ sends this orbit to a partner
orbit. This operation exchanges the relative pole sectors,
preserves $A_H$ and negates $K_H$. In particular the partner
orbit has probability $e^{-2K_H}$ times that of the original
orbit. Pairing terms gives the Nishimori sign identity \cite[Lemma~C.2]{PeiGadget}
\[
 \E_p f(-K_H)=\E_p\!\left[e^{-2K_H}f(K_H)\right],
 \qquad K_H=K_H(\gamma(p)).
\]
Equivalently, for each pair of orbits the masses of couplings
$K_H$ and $-K_H$ are proportional to $e^{K_H}$ and $e^{-K_H}$.
The pair average of $e^{-K_H}$ is then $\sech K_H$. This agrees
with the identity for a self-paired orbit, for which $K_H=0$.
Thus $v(p)=\E_p\sech K_H$. At the channel temperature
$\theta=\vartheta$ and
\[
 m_1=\vartheta,\qquad
 m_2=\frac{\vartheta+\tau}{1+\vartheta\tau},\qquad
 m_3=\frac{\vartheta-\tau}{1-\vartheta\tau}.
\]
For rational $p$ all weights and $x_{\mathbf n}$ in
\eqref{eq:mixture} are rational. The moment used in
Proposition~\ref{prop:ML} can be evaluated as
\begin{equation}
 \label{eq:vmixture}
 v(p)=\sum_{\mathbf n} w_{\mathbf n}\sqrt{1-x_{\mathbf n}^2}.
\end{equation}

\subsection{Minimum costs}

Recall $D_B=m_B(-1)-m_B(+1)$. An edge with sign $J$ has
$D_B=J$. For two blocks in parallel the costs add at each fixed
terminal orientation, so $D_{\parallel}=D_1+D_2$. For two
blocks in series, if both differences are nonzero, the
preferred products on the two blocks can be satisfied
simultaneously precisely when the outer product is
$\sgn(D_1D_2)$. For the opposite outer product, one of the
blocks must use its higher-cost orientation and the smaller
penalty is $\min(|D_1|,|D_2|)$. If either difference vanishes,
both outer products incur the same minimum cost. In all cases
\[
 D_{\mathrm{series}}=\sgn(D_1D_2)\min(|D_1|,|D_2|).
\]
It follows that a path has difference $c_i$. The two paths
in parallel have difference $c_1+c_2$. In series with the
connectors, this is zero when the path signs disagree and
equals $s_1s_2\varepsilon$ when they are both $\varepsilon$.
Adding the direct edge shows that the unit has difference
$s_d$ when the paths disagree, $2s_d$ when the second summand
agrees with $s_d$, and zero on cancellation.

The terminal edges of $H$ each have unit absolute difference.
Consequently, if $s_a,s_b$ are their signs,
\begin{equation}
 \label{eq:DH}
 D_H=s_as_b\prod_{i=1}^k s_d^{(i)}
       \ \one[\text{no unit cancels}]\ \in\{0,1,-1\},
\end{equation}
and $\Pp_p(D_H\ne0)=\rho(p)=(1-P_3(p))^k$. If $D_H=-1$,
the product of the $k+2$ edge signs in \eqref{eq:DH} must be
negative. The probability that this product is negative is
$\eta(p)=[1-(1-2p)^{k+2}]/2$, giving the bound used in
Proposition~\ref{prop:low}.

The cancellation probability $P_3$ increases with $p$ on
$(0,1/2)$. Treating the expression in \eqref{eq:unit-law}
as a function of $q,a$ gives
$\partial_q P_3=2(q+a-1)=\vartheta^3-\vartheta^b>0$
and $\partial_a P_3=2q-1<0$. As $p$ grows, $q$ increases
and $a$ decreases. It follows that $\rho(p)$ decreases.
Also $\eta(p)$ increases, since $\vartheta$ decreases.

\subsection{Zero-temperature coupling limit}

Let $y=e^{-2\beta}$. Then $\theta=(1-y)/(1+y)$ and
\[
 e^{2(\beta-\kappa_2)}=\frac{1-\tau}{y(1+\tau)},\qquad
 1-\tau=(1-\theta^2)+\theta^2(1-\tanh(2\kappa)).
\]
The first term of $1-\tau$ is $4y/(1+y)^2$. For the second,
\[
 \begin{split}
 1-\tanh(2\kappa)&\le 2e^{-4\kappa},\\
 e^{-2\kappa}
 &=\frac{1-\theta^b}{1+\theta^b}
   \le b(1-\theta)\le 2by.
 \end{split}
\]
It follows that $(1-\tau)/y\to4$ and $1+\tau\to2$. Hence
$e^{2(\beta-\kappa_2)}\to2$ and $m_3\to1/3$, while
$m_1,m_2,\theta\to1$. For any fixed disorder in $H$ containing
$n$ cancellations, \eqref{eq:mixture} gives
$|\tanh K_H|\to3^{-n}$. In a cancelling unit the two minimum
costs coincide. The ratio of their two boundary partition
functions tends to $2$ in favor of the direct-edge orientation,
so the two ground-state multiplicities have this ratio as well.

\section{Numerical bounds}
\label{app:bounds}

The four inequalities used in the proof are listed in
Table~\ref{tab:bounds}. Each strict upper bound is a terminating
decimal interpreted as an exact rational.

\begin{table}[htbp]
\centering
\begin{tabular}{lll}
 Quantity & Rate $p$ & Strict upper bound\\
 \hline
 $v(p)$ & $3/2500$ & $\vMLBound$\\
 $\rho(p)$ & $13/25000$ & $\rhoClassBound$\\
 $\bar r_\infty(p)$ & $11/10000$ & $\rErrorBound$\\
 $3g(p)$ & $1/5000$ & $\gLowBound$
\end{tabular}
\caption{The first three bounds are strictly below $1/3$. The final
bound is strictly below $1$ because it already includes the cycle
count factor $3$.}
\label{tab:bounds}
\end{table}

For $\rho$, $\bar r_\infty$ and $3g$, substitute the rational $p$
into \eqref{eq:unit-law}, \eqref{eq:rbar} and
\eqref{eq:cher-envelope} as appropriate. These expressions use
rational operations and integer powers only. Each comparison in
the last three rows can therefore be made by cross-multiplying
positive denominators.

For $v$, evaluate the rational $x_{\mathbf n}$ and $w_{\mathbf n}$
from \eqref{eq:mixture} at $\theta=\vartheta$. Square-root
enclosures for \eqref{eq:vmixture} can be computed using integers.
For each $1-x_{\mathbf n}^2=A/B$ with $0\le A\le B$, set $M=10^{20}$
and let $h$ be the integer square root of
$\lfloor M^2 A/B\rfloor$. Then
\[
 \frac{h}{M}\le\sqrt{A/B}<\frac{h+1}{M},
\]
since $h^2B\le M^2A<(h+1)^2B$. Multiplying each upper endpoint
by $w_{\mathbf n}$ and summing the 66 terms gives a rational
upper bound strictly less than $\vMLBound$ at $p=3/2500$.
When $h^2B=M^2A$, the checker uses the exact endpoint $h/M$
for both bounds. The weights sum to one, so the upper and lower
sums differ by at most $1/M$.

\section{Exact bounds for repeated measurements}
\label{app:repeated-bounds}

Let $v_*=v(3/2500)$, $b_*=b(1/2000)$ and
$a_*=\bar\alpha(1/9000)$, with $\bar\alpha$ as in
\eqref{eq:history-alpha}. Each decimal below denotes an exact
rational used as a strict upper bound:
\begin{equation}
\label{eq:repeated-constants}
 \begin{aligned}
 v_*&<0.237, & b_*&<0.044711, & \rho(13/25000)&<0.330,
       & a_*&<0.23443,\\
 3v_*+2b_*&<0.801, & 4v_*+b_*&<0.993, & 4v_*+2b_*&<1.04,\\
 3a_*+2b_*&<0.7927, & 4a_*+b_*&<0.9825.
 \end{aligned}
\end{equation}
For $v_*$ use the finite sum and the square-root enclosures of
Appendix~\ref{app:bounds}. For $b_*$,
$b_*^2=1999/10^6<(44711/10^6)^2$, giving the stated bound and,
together with $v_*<0.237$, the three maximum-likelihood comparisons.
For the remaining bounds, write $\vartheta=1-2p$ and use
\[
 Q(p)=\frac{1-\vartheta^{1000}}{2},\qquad
 A(p)=\frac{1+\vartheta^3}{2},\qquad
 \rho(p)=\left(1-(1-Q(p))^2(1-A(p))-Q(p)^2 A(p)\right)^{10}
\]
from \eqref{eq:unit-law} and \eqref{eq:DH}. Cross multiplication
at the rational endpoints gives
\[
 \rho(13/25000)<\frac{329352}{10^6},\qquad
 1-\rho(1/9000)<\frac{97400}{10^6}.
\]
For the tighter comparisons involving $a_*$, apply the square-root
recipe of Appendix~\ref{app:bounds} at scale $M=10^{20}$.
For rational $z\ge0$, denote its upper endpoint by $U_M(z)$.
With $p_0=1/9000$, the exact comparisons are
\[
 1-\rho(p_0)+U_M\!\left(\frac{p_0}{1-p_0}\right)
             +12U_M\big(p_0(1-p_0)\big)<\frac{234426}{10^6},
 \qquad b_*<\frac{44711}{10^6}.
\]
These give $3a_*+2b_*<792700/10^6$ and
$4a_*+b_*<982415/10^6<0.9825$. The repeated-round certificate
evaluates these finite expressions using integer and rational
arithmetic.

\end{document}